\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.6cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sharp constants in same-density section comparisons},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Busemann--Petty problem, generalized intersection bodies, outer volume ratio, Radon transform}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Sharp constants in same-density section comparisons]{Sharp constants in same-density section comparisons}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    {\scriptsize Y.\,Peng: \url{https://orcid.org/0009-0005-6237-0079}\quad H.\,Tang: \url{https://orcid.org/0009-0005-6434-6734}\quad Z.\,Zheng: \url{https://orcid.org/0009-0002-0864-5009}\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\R}{\mathbb R}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\E}{\mathbb E}
\begin{document}
\begin{abstract}
We disprove the proposed outer-volume-ratio bound for same-density central section comparisons, even with strictly positive even Schwartz densities, and show that the mass ratio can diverge while the outer volume ratio tends to one. For a fixed strictly convex symmetric body the optimal constant is the $k$-th power of its Banach--Mazur distance to generalized $k$-intersection bodies, and is realizable with arbitrarily close comparison bodies. Uniformly for all section dimensions $m=n-k$, the $k$-th root of the worst constant has order $\sqrt m$, attained up to absolute constants by the cube.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
The classical question of Busemann and Petty \cite{BP1956} asks whether ordering the volumes of all central hyperplane sections of two centrally symmetric convex bodies orders their full volumes. Its weighted counterpart replaces Lebesgue measure by a common density and turns the problem into quantitative control of mass from section data. Such control is particularly pertinent when the ambient measure may concentrate on regions where the two bodies differ: a comparison valid for every section must persist for the full integral. In the isomorphic formulation, the relevant question is not only whether an upper bound exists but how its sharp constant depends on the geometry of the first body and on the dimension of the sections.

Let $K,L$ be origin-symmetric convex bodies in $\R^n$ and let $f$ be a nonnegative density on $\R^n$. For $1\le m<n$, put $k=n-m$ and consider
\begin{equation}\label{section}
 \int_{K\cap E}f\,dx_E\le\int_{L\cap E}f\,dx_E
                    \qquad(E\in G_{n,m}),
\end{equation}
where $G_{n,m}$ is the Grassmannian of $m$-dimensional linear subspaces and $dx_E$ is induced Lebesgue measure, not normalized on a section. Write $\mu_f(A)=\int_Af(x)\,dx$. The isomorphic Busemann--Petty problem asks for an upper bound on $\mu_f(K)/\mu_f(L)$ under \eqref{section}.

For central hyperplanes, Koldobsky and Zvavitch \cite[Theorem 1]{KZ14} established the bound by the Banach--Mazur distance of $K$ to the class $\mathcal I_n$ of intersection bodies. Giannopoulos, Koldobsky and Zvavitch \cite[Section 4.1, following (4.3)]{GKZ} asked whether the smaller outer volume ratio distance can replace it. Their adjacent question about the worst dimension dependence is settled by Koldobsky--Zvavitch \cite[Theorem 1.2]{KZ26}: the worst hyperplane comparison constant is of order $\sqrt n$, and their argument employs separated supports with a common positive density added. We use this general support-separation principle and address the distinct outer-volume-ratio and fixed-body questions. Galicer--Haddad--Singer \cite[Definition 2, Theorem 3 and Corollary 4]{GHS} treat multiple densities in general codimensions and obtain the Banach--Mazur distance bound to generalized intersection bodies, including its unweighted same-density application. We prove here the matching fixed-body lower bound for strictly convex bodies, together with a uniform improvement of the worst order expressed in terms of the section dimension rather than the ambient dimension. Related distance and slicing bounds for intersection bodies and generalized intersection bodies appear in \cite{KPZ,Haddad}.

For a class of symmetric star bodies $\mathcal B$, write
\[
 d_{\rm ovr}(K,\mathcal B)=\inf_{K\subset B\in\mathcal B}
 \left(\frac{|B|}{|K|}\right)^{1/n}.
\]
For $BP_k^n$, the class of generalized $k$-intersection bodies, put
\[
 d_k(K)=\inf\{d:K\subset B\subset dK,\ B\in BP_k^n\}.
\]
The star bodies $B$ in this infimum need not be convex. The class $BP_1^n$ is $\mathcal I_n$ and the Banach--Mazur distance to this linearly invariant class has the stated inclusion form. Denote by $C_k(K)$ the supremum of $\mu_f(K)/\mu_f(L)$ under \eqref{section} over all origin-symmetric convex bodies $L$ and strictly positive even Schwartz densities $f$. 
These results leave three quantitative questions in the same-density setting: whether an outer volume ratio alone controls the mass ratio, which geometric distance gives the exact fixed-body comparison constant, and whether the worst growth depends on the smaller section dimension $m$ rather than the ambient dimension $n$. Their separation matters because the outer volume ratio ignores radial discrepancies on small sets of directions, whereas a Banach--Mazur inclusion controls them uniformly. The theorems below answer the proposed outer-volume-ratio comparison negatively, determine the exact constant under strict convexity, and specify the order of growth for every codimension.

\begin{theorem}\label{counter}
There are origin-symmetric convex bodies $K,L$ in $\R^{1024}$ and a strictly positive even Schwartz density $f$ satisfying strict central hyperplane comparisons in \eqref{section}, with
\[
 \mu_f(K)/\mu_f(L)>2.14,\qquad d_{\rm ovr}(K,\mathcal I_{1024})<2.07.
\]
In particular the proposed outer-volume-ratio bound in \cite{GKZ} is false.
\end{theorem}

\begin{theorem}\label{fixed}
For every symmetric convex $K$ and $1\le k<n$ one has $C_k(K)\le d_k(K)^k$. If $K$ is strictly convex, this is equality, even if the supremum is restricted to comparison bodies $L$ in any prescribed Hausdorff neighborhood of $K$. Also, for every symmetric convex $K\notin BP_k^n$,
\[
 d_{\rm ovr}(K,BP_k^n)<d_k(K).
\]
\end{theorem}

\begin{theorem}\label{order}
There are absolute constants $c,C>0$ such that for every $1\le m<n$ and $k=n-m$,
\[
 c\sqrt m\le C_k([-1,1]^n)^{1/k}
 \le \sup_K C_k(K)^{1/k}\le \sup_K d_k(K)\le C\sqrt m .
\]
Furthermore, for every $A\ge4$ and $m\ge C_1A^2$ there exists a symmetric convex $K$ with
\[
 d_{\rm ovr}(K,BP_k^n)\le1+C_2e^{-A^2/2},
 \qquad C_k(K)^{1/k}\ge c\sqrt m/A
\]
for absolute constants $C_1,C_2$. In particular, in the hyperplane case the mass ratio can tend to infinity even with outer volume ratio tending to one.
\end{theorem}
Theorem~\ref{order} compares $k$-th roots, so the absolute factors occur to the $k$-th power in the original ratios. Determining optimal absolute constants, sharp dependence on the outer-volume-ratio excess, and equality for bodies with flat boundary portions are natural remaining questions.

Section~\ref{sec:duality} establishes the fixed-body formula; Section~\ref{sec:products} derives projection and axial-ball estimates. Section~\ref{sec:counter} constructs the explicit counterexample, while Sections~\ref{sec:lower} and~\ref{sec:upper} establish the matching lower and upper bounds.

\section{Radon duality and the fixed-body constant}\label{sec:duality}
Let $\sigma$ and $\nu$ be the invariant probability measures on $S^{n-1}$ and $G_{n,m}$, respectively, and let
\[
 Rg(E)=\fint_{S^{n-1}\cap E}g(\theta)\,d\theta
\]
be the average over the unit sphere of $E$. In the Banach space of continuous even functions on the unit sphere define the closed convex cone
\[
 \mathcal C=\{h:\int hg\,d\sigma\ge0\text{ for every continuous even }g
                                                \text{ with }Rg\ge0\}.
\]
For positive continuous even $w$ put
\[
 D(w)=\inf\{d:w\le h\le dw,\ h\in\mathcal C\}.
\]
The constant function one is in the cone, by rotational invariance, so $1\le D(w)<\infty$.

The cone is exactly the set of continuous even functions satisfying $h\,d\sigma=R^*\eta$ distributionally for some finite nonnegative measure $\eta$ on $G_{n,m}$. In one direction the representation immediately implies the required inequality. Conversely the map $Rg\mapsto\int hg\,d\sigma$ on the range of $R$ is well-defined, since if $Rg=0$ one tests both $g$ and $-g$ and obtains equality. It is positive and its norm is its value at the constant one, because for any $v$ in that range with $\|v\|_\infty\le1$ the functions $1\pm v$ belong to the range and are nonnegative. Hahn--Banach extends it preserving the norm and the value at one to all continuous functions on the Grassmannian. The extension remains positive: if $0\le v\le1$, then the extension evaluated at $1-v$ is at most the norm, equal to its value at one, hence its value at $v$ is nonnegative. Riesz representation gives the desired measure. By the Radon characterization of generalized intersection bodies \cite[Definition 2]{GHS}, taking $w=\rho_K^k$ gives $D(w)=d_k(K)^k$, where $\rho_K$ is the radial function of $K$.

It is convenient to establish the fixed-body formula in a weighted setting. Let $W$ be strictly positive and even, continuous off the origin, with $r^kW(r\theta)$ nondecreasing along every positive ray, and write
\[
 w(\theta)=\rho_K(\theta)^kW(\rho_K(\theta)\theta).
\]
This weight is locally integrable: on every bounded ball the monotonicity gives $W(r\theta)\le Cr^{-k}$, and $k<n$. For the same section tests \eqref{section}, consider the ratio of $\int_K Wf$ to $\int_L Wf$. We will show its supremum is at most $D(w)$ in general and exactly $D(w)$ for strictly convex $K$, even with $L$ arbitrarily close to $K$. Theorem~\ref{fixed} follows for $W=1$, apart from the volume-distance comparison proved separately below.

\subsection{The upper inequality}
Evenness of the density can be assumed by symmetrization without changing the integrals for symmetric bodies or their central sections. For continuous $f$ set
\[
 g(\theta)=\int_{\rho_L(\theta)}^{\rho_K(\theta)}
               r^{m-1}f(r\theta)\,dr.
\]
Polar coordinates on each subspace give $Rg\le0$. The sign of $g$ is determined by the ordering of the two radii wherever it is nonzero. With $g_+=\max(g,0)$ and $g_-=\max(-g,0)$, any $w\le h\le dw$ in the cone yields
\[
 \begin{aligned}
 \frac1{|S^{n-1}|}\int_{K\setminus L}Wf
 &\le\int wg_+\,d\sigma
 \le\int hg_+\,d\sigma\le\int hg_-\,d\sigma\\
 &\le d\int wg_-\,d\sigma\le\frac d{|S^{n-1}|}\int_{L\setminus K}Wf .
 \end{aligned}
\]
Indeed on the first difference set the radial factor $r^kW(r\theta)$ is at most its value at $\rho_K$, while on the second it is at least that value. The middle inequality uses $-g$ in the defining cone condition. Adding the common mass and $d\ge1$ proves the bound and taking the infimum gives $D(w)$. In the unweighted case this also holds for nonnegative Borel densities with finite total masses and almost-everywhere finite common sectional mass, under almost-everywhere section comparisons. The difference sets are away from the origin; for weighted finite masses, continuity and positivity of $W$ on the relevant compact annulus likewise ensure $g\in L^1(\sigma)$. Use the rotation group's smooth nonnegative approximate identities to approximate $g$ in $L^1$; the equivariance of $R$ preserves its nonpositivity under averaging. The cone inequality for the smooth functions then passes to the limit against continuous $h$. 

\subsection{Dual witnesses with separated angular supports}
Suppose $1<d<d'<D(w)$. The cone is disjoint from the nonempty open convex order interval $\{h:w<h<d'w\}$. Hahn--Banach separation gives a nonzero finite even signed measure $\xi$ that is nonpositive on the cone and nonnegative on this open interval: the normalization follows from the cone property and its containing zero. Testing constants on the cone gives $\xi^-\ne0$. Testing the interval in the form $w(1+(d'-1)v)$, with $v$ continuous even and strictly between zero and one, yields
\[
 \int w\,d\xi^+\ge d'\int w\,d\xi^-.
\]
To justify the infimum of this interval integral, approximate the indicator of the negative Jordan-measure set by continuous even functions in $L^1(w|\xi|)$, and move their values a small distance into $(0,1)$. The two Jordan parts are mutually singular and the infimum is precisely the displayed positive-part integral minus $d'$ times the negative-part integral.

For nonnegative continuous $a$ on the Grassmannian, the adjoint $R^*a$ is the continuous function obtained by averaging $a$ over the subspaces containing a given unit vector, with the invariant conditional probability. This follows by integrating the invariant incidence measure on pairs $(\theta,E)$ with $\theta\in E$. It belongs to the cone, so $\int R^*a\,d\xi\le0$. Convolve $\xi$ with a smooth nonnegative approximate identity on the compact rotation group. This produces smooth even densities $\phi_j$ with respect to $\sigma$ and preserves the inequality $\int R^*a\,\phi_j\,d\sigma\le0$ by rotation equivariance and positivity of the averaging. Equivalently $R\phi_j\le0$ pointwise by continuity. The measures $\phi_j\,d\sigma$ converge weak-star to $\xi$, and
\[
 \int w|\phi_j|\,d\sigma\longrightarrow\int w\,d|\xi|.
\]
For the lower limit use the weak-star lower semicontinuity of the variation norm with the positive continuous weight. For the upper limit use the triangle inequality under the rotation average and uniform convergence of the corresponding averages of $w$ to $w$. Combining variation convergence with convergence of the signed integrals against $w$ gives convergence of the two weighted Jordan-part integrals separately.

Choose $j$ sufficiently large that the ratio of the positive to negative weighted integrals is more than $d$. Subtract a sufficiently small positive constant from $\phi_j$ to obtain a smooth even $\phi$ with $R\phi<0$ uniformly on the compact Grassmannian and $\int w\phi_+>d\int w\phi_-$. Cut each sign part close to zero with smooth scalar cutoffs, choosing smooth nonnegative even functions $\psi_\pm$ uniformly close to $\phi_\pm$ whose supports satisfy $A_\pm=\supp\psi_\pm\subset\{\pm\phi\ge b\}$ for some $b>0$. Uniform continuity of all integrals and of $R$ in the supremum norm ensures that the strict inequalities survive:
\begin{equation}\label{witness}
 R(\psi_+-\psi_-)<0,\qquad\int w\psi_+\,d\sigma>d\int w\psi_-\,d\sigma.
\end{equation}
Both supports are nonempty and disjoint compact antipodally symmetric sets.

\subsection{Realizing the witness by a single density}
Assume now that $K$ is strictly convex. For small $t>0$ define
\[
 L_t=\operatorname{conv}\left((1-t)K\cup
 \{(1+t)\rho_K(v)v:v\in A_-\}\right).
\]
This is symmetric convex and lies between $(1-t)K$ and $(1+t)K$, hence tends to $K$ in Hausdorff distance. Its radial function equals $(1+t)\rho_K$ on $A_-$ by containment and the chosen boundary points. On $A_+$ it equals $(1-t)\rho_K$ for all sufficiently small $t$, as follows. For $u\in A_+$ choose a supporting linear functional $\ell$ with $\ell(\rho_K(u)u)=\max_K\ell=1$. The set of all such pairs $(u,\ell)$ is compact, since $K$ contains a positive-radius ball and the conditions are closed. Strict convexity implies $\ell(\rho_K(v)v)<1$ whenever $v\in A_-$: otherwise the same supporting hyperplane would contain two distinct boundary points and the segment between them. Compactness over both support sets gives a uniform gap. Thus for sufficiently small $t$, all added points have $\ell$-value at most $1-t$. Every point of $L_t$ then has value at most $1-t$, so its radius in the $u$ direction is at most $(1-t)\rho_K(u)$, as required.

Write $s=t\min\rho_K/12$, choose smooth even $\widetilde\rho$ with $\|\widetilde\rho-\rho_K\|_\infty<s$, and a nonnegative smooth probability kernel $\eta$ supported in $(-1,1)$. For $r>0$ define the compactly supported nonnegative even smooth density $f_t$ by
\[
 r^{m-1}f_t(r\theta)=
 \frac{\psi_+(\theta)}s\eta\left(\frac{r-\widetilde\rho(\theta)+3s}s\right)
 +\frac{\psi_-(\theta)}s\eta\left(\frac{r-\widetilde\rho(\theta)-3s}s\right),
\]
and extend by zero around the origin. The radial locations of the two terms have signed offsets from $\rho_K$ between $s$ and $5s$ in magnitude, since the radius approximation error is less than $s$. The positive layer is inside $K$ and outside $L_t$ on $A_+$, while the negative-labelled layer is inside $L_t$ and outside $K$ on $A_-$. Indeed the two radial shell widths $t\rho_K$ are at least $12s$. The two contributions to the section difference are therefore exactly
\[
 \int_{K\cap E} f_t-\int_{L_t\cap E} f_t
   = |S^{m-1}| R(\psi_+-\psi_-)(E)<0.
\]
The weighted total masses tend respectively, as $t\downarrow0$, to $|S^{n-1}|\int w\psi_+\,d\sigma$ and $|S^{n-1}|\int w\psi_-\,d\sigma$, by uniform continuity of $r^kW(r\theta)$ on the compact annulus and normalization of the kernels. By \eqref{witness} their ratio is greater than $d$ for sufficiently small $t$. Fix such a $t$ and add a sufficiently small positive multiple of the standard Gaussian density to $f_t$. Section differences of the Gaussian between the bodies are uniformly bounded, so the strict uniform margin persists. The weighted masses are finite and vary continuously with this multiple, hence their ratio remains greater than $d$. The resulting density is strictly positive even Schwartz, and is the same for both bodies and every section test.

Letting $d\uparrow D(w)$ and taking $t$ as small as necessary yields equality of the supremum with $D(w)$, even in every prescribed neighborhood of $K$. If $D(w)=1$, equality is realized by $L=K$. On bodies with flat boundary segments the uniform support-functional gap used in the lower realization may fail.

This also proves the weighted extensions: for $W(x)=|x|^\beta$ with $\beta\ge-k$, the best constant for strict convexity is $D(\rho_K^{k+\beta})$, and for $\beta=-k$ it is one. More generally take $W(r\theta)=r^{-k}u(\theta)$ with any positive continuous even angular weight $u$, giving best constant $D(u)$ independent of the strictly convex body. For $\beta<-k$, the radial weight $r^{k+\beta}$ decreases, so the radial comparison used above reverses.

\subsection{A strict difference between the distances}
The outer volume ratio is always at most $d_k(K)$ since $K\subset B\subset dK$ implies $|B|\le d^n|K|$. Suppose they were equal. Choose cone functions $h_j$ with $w\le h_j\le(D(w)+1/j)w$, where now $w=\rho_K^k$. Their corresponding star bodies have volume proportional to $\int h_j^{n/k}\,d\sigma$. Equality of the distances and the upper inclusion imply
\[
 \int h_j^{n/k}\,d\sigma\longrightarrow
 D(w)^{n/k}\int w^{n/k}\,d\sigma.
\]
As all $h_j$ have a uniform positive lower bound, the mean-value theorem for the power $n/k$ gives
$\int((D(w)+1/j)w-h_j)\,d\sigma\to0$, hence $h_j\to D(w)w$ in $L^1(\sigma)$. Testing against each continuous $g$ with $Rg\ge0$ passes the cone inequality to the limit. Thus $D(w)w\in\mathcal C$, and homogeneity gives $w\in\mathcal C$, equivalent to $K\in BP_k^n$. This proves the strict comparison for bodies outside the class without strict convexity and finishes Theorem~\ref{fixed}.

\section{Projection products and affine section bounds}\label{sec:products}
We use the following geometric projection inequality. Let $V$ be an $\ell$-dimensional Euclidean space, with orthogonal projections $P_i$ onto subspaces $V_i$ and $c_i>0$ such that $\sum_i c_iP_i=I_V$. If a bounded measurable set $A\subset V$ satisfies $P_i A\subset B_i$ for bounded measurable sets $B_i\subset V_i$, then
\begin{equation}\label{BL}
 |A|\le\prod_i |B_i|^{c_i}.
\end{equation}
This is a special case of the geometric Brascamp--Lieb inequality; we include a self-contained heat-flow proof. If one $B_i$ has measure zero, its inverse projection has measure zero on bounded regions by Fubini, so only positive measures need be considered. For each $i$ evolve $\mathbf1_{B_i}$ under the standard heat kernel with generator the Laplacian on $V_i$, writing the resulting positive function as $f_i(t,y)$. For $t>0$ consider $F_t(x)=\prod_i f_i(t,P_i x)^{c_i}$. Since $\partial_t\log f_i=\Delta\log f_i+|\nabla\log f_i|^2$,
\[
 \frac{d}{dt}\int_V F_t
 =\int_V F_t\left(\sum_i c_i|v_i|^2-
                          \left|\sum_i c_i v_i\right|^2\right)\ge0,
 \qquad v_i=\nabla\log f_i(t,P_i x)\in V_i .
\]
For the equality, integrate the Laplacian of $\log F_t$ by parts. Boundedness of the initial supports and the heat kernel's Gaussian tails justify differentiation and integration by parts, for $t$ in any compact positive interval: the product has Gaussian decay because $\sum_i c_i |P_i x|^2=|x|^2$, and logarithmic gradients have at most linear growth from the explicit kernel differentiation formula. Nonnegativity follows since the map $(v_i)\mapsto\sum_i c_i v_i$ is a contraction from the Hilbert direct sum with squared norm $\sum_i c_i|v_i|^2$: its adjoint sends $x$ to $(P_i x)_i$, an isometry by the projection identity. As $t\downarrow0$, convergence to the indicators almost everywhere on each subspace and Fubini for the surjective projections give by Fatou that the initial product integral is at most the positive-time integrals. As $t\to\infty$, rescale $x=\sqrt{t}\,y$; the limiting heat kernels are $|B_i|(4\pi)^{-\dim V_i/2}e^{-|P_iy|^2/4}$ after multiplication by the corresponding $t^{\dim V_i/2}$. The trace identity $\sum_i c_i\dim V_i=\ell$ cancels the volume rescaling. Dominated convergence follows from bounded supports and the same summed-square identity, and the limiting integral is $\prod_i|B_i|^{c_i}$ because the remaining factors form the normalized Gaussian on $V$. The initial product equals one on $A$, proving \eqref{BL}.

Let $\kappa_j=|B_j|$ denote Euclidean unit-ball volume. We will use
\begin{equation}\label{volballs}
 (2/\sqrt j)^j\le\kappa_j\le(2\pi e/j)^{j/2},
 \qquad\frac{\kappa_m}{\kappa_n}\ge(m/(2\pi))^{k/2}.
\end{equation}
The lower bound follows from the inscribed cube. For the upper bound compare the integral of $e^{-j|x|^2/2}$ over the ball, where its value is at least $e^{-j/2}$, with the full Gaussian integral $(2\pi/j)^{j/2}$. For the last inequality integrate cross-sections of the unit ball to express $\kappa_n/\kappa_m=\int_{B_k}(1-|z|^2)^{m/2}\,dz$, then bound by $\int_{\R^k}e^{-m|z|^2/2}\,dz$.

\subsection{Affine sections of a cube probability measure}
For the uniform probability density of an $n$-cube of side $b$, its integral on any affine $m$-dimensional plane is at most $(\sqrt e/b)^k$. To prove this translate the plane to the linear space $E$. For each nonzero $P_E e_i$ put $a_i=|P_Ee_i|$, and let $P_i$ denote projection in $E$ onto the span of that vector. Then $\sum_i a_i^2P_i=I_E$ by expanding the identity on $\R^n$ and restricting to $E$. The projections of the section onto these lines lie in intervals of length at most $b/a_i$, since the corresponding ambient coordinate is restricted to an interval of length $b$. Applying \eqref{BL}, its volume is at most
\[
 \prod_{a_i>0}(b/a_i)^{a_i^2}
 =b^m\exp\left(-\frac12\sum_{a_i>0}a_i^2\log(a_i^2)\right)
 \le b^m e^{k/2}.
\]
Here $-u\log u\le1-u$ for $0<u\le1$ (also at zero by continuity) and $\sum_i(1-a_i^2)=n-m=k$. Dividing by the cube volume $b^n$ proves the claim. Convolution with any probability kernel preserves the bound, since integration on a translated plane is included, by Fubini. Multiplication by any cutoff taking values in $[0,1]$ also preserves it.

\subsection{A complementary density supported on axial balls}
Assume $n\ge1024$. Let $R_0=199/100$ and $\delta=(32\sqrt n)^{-1}$. Start with the uniform probability measures on balls of radius $R_0$ centered at $\pm3e_i$, $1\le i\le n$, and mix them with equal weights. Convolve with a smooth even probability kernel supported in $\delta B_n$, to give a smooth even probability density $q$. Each point in its support has, for at least one coordinate, absolute value at least $3-R_0-\delta>1$, and has Euclidean norm at most $3+R_0+\delta<5$. Thus it is supported in $5B_n\setminus[-1,1]^n$.

For any $E\in G_{n,m}$, consider the randomly selected translated center $c=\pm3e_i+u$, where $u$ is the smoothing variable independent of the center. Let $D_E=|P_{E^\perp}c|$. Averaging signs first cancels the cross term, so
\[
 \E D_E^2\le\frac9n\sum_i|P_{E^\perp}e_i|^2+\delta^2
 =9k/n+\delta^2 .
\]
The integral of the probability density of its ball on $E$ equals
$\kappa_m(1-D_E^2/R_0^2)_+^{m/2}/(\kappa_nR_0^k)$, by the Euclidean ball-section formula (which vanishes when the section misses the ball). For $m\ge2$, the scalar function $(1-x)_+^{m/2}$ is convex and nonincreasing on $x\ge0$. Fubini and Jensen's inequality therefore give
\begin{equation}\label{axial}
 \int_E q\ge\frac{\kappa_m}{\kappa_nR_0^k}
      \left(1-\frac{9k/n+\delta^2}{R_0^2}\right)_+^{m/2}.
\end{equation}

\section{An explicit counterexample to the outer-volume-ratio bound}\label{sec:counter}
Take $n=1024$, $k=1$, $m=1023$, $K=[-1,1]^n$, $L=5B_n$. In this dimension $\delta=1/1024$. Use the density $q$ above. Take also the uniform probability density on the cube of side $9/5$ centered at the origin, convolve with the same smoothing kernel, and multiply by a smooth radial cutoff in $[0,1]$ which vanishes for $|x|\le11/2$ and equals one for $|x|\ge6$. The resulting smooth even density $p$ is supported in $K\setminus L$: each coordinate is at most $9/10+\delta<1$ in absolute value. The lost mass is at most
\[
 \kappa_n\left(\frac{6+\delta}{9/5}\right)^n<2^{-n}.
\]
This follows because a point of the initial cube can contribute to the removed part only if it lies within distance $6+\delta$ of zero; bound that volume by the ball volume and divide by the original cube volume. The last strict estimate follows from \eqref{volballs} with $n=1024$, $\pi<22/7$ and $e<68/25$.

The affine-section bound gives $\int_Ep\le5\sqrt e/9<11/12$ (since $e<68/25<1089/400=(33/20)^2$). Equation \eqref{axial} with \eqref{volballs} gives
\[
 \left(\int_Eq\right)^2
 \ge\frac{1023}{2\pi R_0^2}
       \left(1-\frac{9/1024+1024^{-2}}{R_0^2}\right)^{1023}>4.
\]
Replacing $\pi$ by $22/7$ gives an explicit rational lower bound exceeding $4$ by exact integer cross multiplication. The preceding volume and cube estimates follow by squaring and substituting $e<68/25$ and $\pi<22/7$.

Let $G$ be the standard Gaussian probability density in $\R^n$, and set
\[
 f=p+\frac{23}{50}q+\frac1{1000}G.
\]
It is strictly positive, even and Schwartz. The supports of the first two terms are separated into the respective differences of the bodies. The Gaussian integral on every hyperplane is $(2\pi)^{-1/2}<1$. Therefore for every hyperplane $E$,
\[
 \int_{K\cap E}f<11/12+1/1000<2\cdot23/50
                 <\int_{L\cap E}f .
\]
Moreover $p$ has mass more than $99/100$, and $q$ has total mass one, so
\[
 \frac{\mu_f(K)}{\mu_f(L)}>
 \frac{99/100}{23/50+1/1000}>2.14.
\]
The ball of radius $\sqrt n$ contains $K$ and belongs to $\mathcal I_n$, so
\[
 d_{\rm ovr}(K,\mathcal I_n)\le\sqrt n\,\kappa_n^{1/n}/2
               \le\sqrt{2\pi e}/2<2.07
\]
by \eqref{volballs} and the same rational upper bounds. This proves Theorem~\ref{counter}.

\section{Arbitrary codimension and outer volume ratios near one}\label{sec:lower}
We give a construction with absolute constants, allowing letters $c,C$ to change from line to line. Fix $A\ge4$ and $m\ge M A^2$ for a sufficiently large universal $M$ to be chosen below, and put
\[
 Q=[-1,1]^n,\qquad T_0=\sqrt n/(2A),\qquad K_A=Q\cap T_0 B_n .
\]
In particular $n\ge1024$ by taking $M$ large enough. We will use the same separated densities for either $K=Q$ or $K=K_A$.

For $k\le n/8$, take $L=5B_n$ and the preceding density $q$. In \eqref{axial}, put $u=(9k/n+\delta^2)/R_0^2$. As $k\ge1$, $\delta^2=(1024n)^{-1}\le k/(1024n)$ and $(9+1/1024)/R_0^2<5/2$, hence $u\le(5/2)k/n\le5/16$. By $\log(1-u)\ge-u/(1-u)$ (integrate $(1-x)^{-1}$ on $[0,u]$), and $m\le n$,
\[
 (1-u)^{m/2}\ge e^{-2k}.
\]
Indeed $mu/(2(1-u))\le(n/2)(5k/(2n))/(11/16)=20k/11<2k$. The lower volume ratio in \eqref{volballs}, together with $m\ge7n/8$, implies $\int_Eq\ge(c_0\sqrt n)^k$.

For $k>n/8$, let $s=6\sqrt{n/m}$ and $L=2sB_n$. Define $q$ as a smooth even cutoff divided by $\kappa_n(2s)^n$, with values in $[0,1]$ before division. Choose the cutoff supported where $|x|<2s$ and $\|x\|_\infty>1$, and equal to one on $s/2\le |x|\le s$, $\|x\|_\infty\ge2$. Such a smooth cutoff is obtained by multiplying a radial bump by $1-\prod_i\chi(x_i)$, where $\chi$ is smooth even, equals one on $[-5/4,5/4]$ and vanishes for $|x_i|\ge2$, with values in $[0,1]$. Thus $q$ is supported in $L\setminus Q$ and has mass at most one. For any $E$, choose $i$ with $|P_Ee_i|\ge\sqrt{m/n}$, using $\sum_i|P_Ee_i|^2=m$. In $E$ the ball of radius $s/8$ centered at $(3s/4)P_Ee_i/|P_Ee_i|$ lies in the radial range above and its $i$-th coordinate is at least $(5s/8)|P_Ee_i|\ge15/4$. Here for every displacement of norm at most $s/8$ in $E$ the coordinate displacement is at most $(s/8)|P_Ee_i|$. Hence the cutoff equals one throughout this ball and
\[
 \int_E q\ge\frac{\kappa_m(s/8)^m}{\kappa_n(2s)^n}
 \ge c_1^n (n/m)^{m/2}(\sqrt n/s)^k
 \ge(c_2\sqrt m)^k.
\]
The second inequality follows by substituting the upper and lower bounds of \eqref{volballs} and collecting absolute numerical factors. For the last, use $s=6\sqrt{n/m}$ and $n<8k$ to absorb $c_1^n$ into an absolute constant to the $k$-th power. Both cases therefore give a single $c_3>0$ with $\int_E q\ge(c_3\sqrt m)^k$ and $L=\ell B_n$ where $\ell\le12\sqrt{n/m}$.

For the density on the other difference set, let $b=1/(2A)$ and smooth the uniform probability density of a center cube of side $b$ by an even smooth probability kernel supported in $(b/4)B_n$. Its support is inside $K_A$: the coordinates have absolute value at most $3b/4<1$, and its Euclidean radius is at most $\sqrt n\,b/2+b/4<T_0$. Multiply it by a smooth cutoff of values in $[0,1]$ which is zero for $|x|\le\ell+1/2$ and one for $|x|\ge\ell+1$. This defines $p$ supported in $K_A\setminus L$ and also in $Q\setminus L$. Its removed mass is at most
\[
 \kappa_n\big((\ell+1+b/4)/b\big)^n
 \le(C A/\sqrt m)^n\le1/2
\]
by \eqref{volballs}, the upper bound for $\ell$ and a sufficiently large $M$. Its section integrals are at most $(\sqrt e/b)^k=(2\sqrt e A)^k$.

Put $\lambda=(4\sqrt e A/(c_3\sqrt m))^k\le1$ by increasing $M$, and define the strictly positive even Schwartz density $f=p+\lambda q+\lambda G$ with the standard Gaussian density. Its Gaussian integral on an $m$-dimensional plane is $(2\pi)^{-k/2}\le1$. For either $K=K_A$ or $Q$ we have
\[
 \begin{aligned}
 \int_{K\cap E}f&\le(2\sqrt e A)^k+\lambda
                   <\lambda(c_3\sqrt m)^k\le\int_{L\cap E}f,\\
 \frac{\mu_f(K)}{\mu_f(L)}&\ge\frac{1/2}{2\lambda}
                              =\frac1{4\lambda}.
 \end{aligned}
\]
The strict section inequality follows from $(4\sqrt e A)^k=2^k(2\sqrt e A)^k$ and $\lambda\le1<(2\sqrt e A)^k$. Thus $C_k(K)^{1/k}\ge c\sqrt m/A$ for an absolute $c$ after taking the $k$-th root. Choosing $A=4$ gives the cube lower bound for sufficiently large $m$. For the remaining bounded values of $m$ (namely $m<16M$), the choice $L=Q$ gives $C_k(Q)\ge1$, after adjusting the absolute constant $c>0$. For $m=1$, strict positivity on every line implies the radii of $K$ are at most those of $L$ directly from the section integrals, so $K\subset L$ and $C_k(K)=1$.

To estimate the volume distance of $K_A$, let $Z$ be standard Gaussian in $\R^n$. On the event $\max_i|Z_i|\le A$ and $|Z|\ge\sqrt n/2$, the vector $T_0Z/|Z|$ lies in $K_A$. The whole radius in that direction is therefore retained in $K_A$. The Gaussian direction is uniform on the sphere, so the fraction of these directions bounds the volume ratio below. Put $p_0=2e^{-A^2/2}$. Coordinate independence and the Gaussian exponential tail bound imply the first event has probability at least $(1-p_0)^n$. Markov's inequality applied to $e^{-|Z|^2/2}$ gives $\Pr(|Z|<\sqrt n/2)\le e^{n/8}2^{-n/2}$. Hence
\[
 \frac{|K_A|}{|T_0B_n|}
 \ge (1-p_0)^n-e^{n/8}2^{-n/2}
 \ge(1-p_0)^n(1-e^{-n/6}).
\]
For the last use $A\ge4$, $p_0\le2e^{-8}$ and
$\log(1-p_0)\ge-p_0/(1-p_0)$ to see that
$e^{1/8}2^{-1/2}/(1-p_0)\le e^{-1/6}$. The ball $T_0B_n$ is in $BP_k^n$. Thus
\[
 d_{\rm ovr}(K_A,BP_k^n)
 \le(1-p_0)^{-1}(1-e^{-n/6})^{-1/n}
 \le1+Ce^{-A^2/2},
\]
using $n\ge MA^2$ with $M$ large. More explicitly $(1-p_0)^{-1}\le1+2p_0$ and the logarithm of the second factor is at most $2e^{-n/6}/n$; its contribution is bounded by an absolute multiple of $e^{-A^2/2}$ when $M\ge3$. This proves the near-one volume-ratio assertion. For example on hyperplanes choose $A=n^{1/4}$ for large $n$: the volume-ratio excess is at most $Ce^{-\sqrt n/2}$ and the mass ratio at least $c'n^{1/4}$. For any fixed $\varepsilon>0$ one can instead choose a fixed $A\ge4$ giving outer volume ratio at most $1+\varepsilon$ and mass ratio at least $c(\varepsilon)\sqrt n$ in the hyperplane case.

\section{Product densities and a random-column upper bound}\label{sec:upper}
We now prove the upper bound $d_k(K)\le C\sqrt m$ in Theorem~\ref{order}. This replaces the ambient dimension in the classical John ellipsoid bound by the section dimension. We start with an estimate for linear combinations of independent uniform points, which also applies to distinct bodies.

\begin{lemma}\label{product}
Let $X_i$, $1\le i\le r$, be independent uniform random points in convex bodies $K_i\subset\R^n$, not necessarily symmetric or identical. For $a\in S^{r-1}$ let $H_a$ be the density of $\sum_i a_i X_i$. Then
\[
 \|H_a\|_\infty\le
 \left(\prod_i |K_i|^{-a_i^2}\right)
 \left(\prod_{i:c_i>0} c_i^{-nc_i/2}\right)
 \le e^{n/2}\prod_i|K_i|^{-a_i^2},
 \qquad c_i=1-a_i^2 .
\]
\end{lemma}
\begin{proof}
If just one coefficient is nonzero it is $\pm1$ and the bound holds directly. Otherwise consider the map $T:(x_1,\ldots,x_r)\mapsto\sum_i a_ix_i$ from the product Euclidean space onto $\R^n$. Because $TT^*=I$, the density at a point $x$ is the volume of the product body on the affine fiber $T^{-1}(x)$ divided by $\prod_i|K_i|$. This follows from the orthogonal splitting into $\ker T$ and the image of the isometry $T^*$. Write $V=\ker T$, and translate the fiber to $V$. Let $T_i:V\to\R^n$ be its $i$-th coordinate map. The projection onto $V$ is the block matrix $(I-aa^{\mathsf T})\otimes I_n$, so $T_iT_i^*=c_iI_n$ and $c_i>0$ for all $i$ in this case. Thus $P_i=T_i^*T_i/c_i$ is the orthogonal projection in $V$ onto the $n$-dimensional image of $T_i^*$, and $\sum_i c_iP_i=I_V$ by summing the coordinate inner products of $V$. The projected set on that subspace is contained in an isometric image of a translate of $c_i^{-1/2}K_i$, since $T_i$ on the image of $T_i^*$ has all singular values $\sqrt{c_i}$. Applying \eqref{BL} yields an upper bound $\prod_i(c_i^{-n/2}|K_i|)^{c_i}$ for the fiber volume. Divide by the product volumes. Finally $-c_i\log c_i\le1-c_i$ and $\sum_i(1-c_i)=1$, giving the bound $e^{n/2}$ for the second product.
\end{proof}

\subsection{A Radon-positive function from independent columns}
Let $m\ge2$, let $X_1,\ldots,X_m$ be independent uniform points in the same symmetric convex body $K$ in $\R^n$, and write the matrix with these columns as $A_0$. Take an independent $a\in S^{m-1}$ uniformly distributed. The random vector $A_0a$ has the density $H=\int H_a\,d\sigma_{m-1}(a)$ from Lemma~\ref{product}. The density is even and supported in $\sqrt m K$, since $\sum_i|a_i|\le\sqrt m$ and $K$ is convex and symmetric. For almost every $a$ at least two coefficients are nonzero. Their independent summands have bounded compactly supported densities, whose convolution is continuous by $L^1$ translation continuity and boundedness; the additional convolutions preserve continuity. The uniform bound $\|H_a\|_\infty\le e^{n/2}|K|^{-1}$ from Lemma~\ref{product} allows dominated convergence in the $a$-average, proving continuity of $H$.

Define the continuous even function
\[
 h(\theta)=k\int_0^\infty H(r\theta)r^{k-1}\,dr.
\]
It has finite integrals by continuity, boundedness and bounded support. We assert $h\in\mathcal C$. For every continuous even $g$ with $Rg\ge0$, polar integration in the ambient space gives
\begin{equation}\label{radonpositive}
 \int hg\,d\sigma=\frac{k}{|S^{n-1}|}\,
 \E\left[|A_0a|^{-m}g\left(\frac{A_0a}{|A_0a|}\right)\right].
\end{equation}
The integrability of the absolute random quantity follows from boundedness of $H$ and $m<n$, because $|x|^{-m}$ is locally integrable in $n$ dimensions. The independently sampled columns are absolutely continuous and $m<n$, so $A_0$ has full column rank almost surely: given each previous set of fewer than $m$ columns, its span has ambient measure zero, and the next column avoids it with probability one.

Condition on such a matrix $A_0$. For each continuous even $g$, denote $E=\operatorname{im}A_0$ and $J=\det(A_0^{\mathsf T}A_0)^{1/2}>0$. A polar-coordinate calculation in $\R^m$, followed by the linear change of variables into $E$, gives
\[
 \int_{S^{m-1}}|A_0a|^{-m}g(A_0a/|A_0a|)\,d\sigma_{m-1}(a)
   =J^{-1} Rg(E).
\]
Indeed integrate $\mathbf1_{\{|A_0z|\le1\}}g(A_0z/|A_0z|)$ over $z\in\R^m$. In polar coordinates the radial integral is $|A_0a|^{-m}/m$, whereas changing variables $y=A_0z$ gives the integral on the unit ball of $E$ times $J^{-1}$, with the same radial factor $1/m$ and then the average $Rg(E)$. This conditional expectation is nonnegative when $Rg\ge0$. Taking the expectation over $A_0$ in \eqref{radonpositive} gives the asserted cone condition. 

\subsection{The isotropic normalization and upper bound}
First, the class $BP_k^n$ is invariant under $\mathrm{GL}(n,\R)$. To verify the precise transformation used here, let $B\in BP_k^n$, $T$ invertible, and $\Psi(\theta)=T\theta/|T\theta|$. Its spherical Jacobian is $|\det T|/|T\theta|^n$, which follows from polar coordinates and ordinary linear volume scaling. Also $\rho_{TB}(\Psi(\theta))=|T\theta|\rho_B(\theta)$. Hence the angular integral against $g$ for $(\rho_{TB})^k$ equals
\[
 |\det T|\int \rho_B(\theta)^k |T\theta|^{-m}g(\Psi(\theta))\,d\sigma.
\]
If $Rg\ge0$, testing the function $|T\theta|^{-m}g(\Psi(\theta))$ on the original subspaces gives nonnegative averages by the preceding full-rank $m$-dimensional change of variables applied to $T|_E$, whose image is $TE$. Thus the displayed integral is nonnegative by the cone condition for $B$, and $TB\in BP_k^n$. Applying this to $T^{-1}$ gives invariance. Consequently it is legitimate to put $K$ in isotropic position with $|K|=1$ and covariance matrix of its uniform probability point $X_i$ equal to $L_K^2I$. Such a position exists by a linear normalization of its positive-definite covariance followed by volume scaling. Klartag and Lehec's dimension-free isotropic-constant theorem \cite[Theorem 1.2]{KL} gives $L_K\le C_0$ for an absolute $C_0$.

At this normalization Lemma~\ref{product} implies $H_a\le e^{n/2}$ for all $a$, so $H\le e^{n/2}$. We next obtain a lower bound on $K/4$. Restrict to $a_1\ge3/4$ and let $Y=\sum_{i=2}^m a_i X_i$. Independence gives the density formula
\[
 H_a(x)=a_1^{-n}\Pr(x-Y\in a_1K).
\]
If $x\in K/4$ and $Y\in K/2$, then $x-Y\in(3/4)K\subset a_1K$ by symmetry and convexity. Since $a_1^{-n}\ge1$, we have $H_a(x)\ge\Pr(Y\in K/2)$. Let $U_0$ be independent uniform on $K/2$. The distribution of $Y+U_0$ has an even log-concave density: after removing zero coefficients its density is a linear marginal of a uniform probability measure on a product of symmetric convex bodies, and Brunn--Minkowski on parallel fibers gives concavity of a positive power of that density (and hence log-concavity). If all coefficients in $Y$ are zero the claim is simply the uniform density of $U_0$. Thus the density has its maximum at zero, by log-concavity and evenness. The covariance bounds, independence and zero means (by symmetry of $K$) give $\E|Y+U_0|^2\le2n C_0^2$. Markov's inequality ensures at least half the mass lies in the ball of radius $2C_0\sqrt n$, whose volume is at most $C^n$ by \eqref{volballs}. Hence the density at zero is at least $c^n$ for an absolute $c>0$. Evaluating the convolution at zero gives $\Pr(Y\in K/2)$ divided by $|K/2|=2^{-n}$, so this probability too is at least $c'^n$.

The spherical cap $a_1\ge3/4$ has probability at least $8^{-m}$ under uniform $a$: the radius-$1/8$ ball centered at $(7/8)e_1$ lies in the unit ball of $\R^m$, and every point of it has directional first coordinate at least $3/4$. By the polar formula for volume, the probability of its radial projection is at least its volume fraction $8^{-m}$. Since $m\le n$, averaging the density bound for such $a$ proves $H\ge c^n$ throughout $K/4$, with a possibly smaller universal $c$. Consequently
\[
 c^n4^{-k}\rho_K(\theta)^k
 \le h(\theta)\le e^{n/2}m^{k/2}\rho_K(\theta)^k .
\]
The lower estimate integrates $H\ge c^n$ up to radius $\rho_K/4$, and the upper integrates $H\le e^{n/2}$ up to the support radius $\sqrt m\rho_K$. Since $h$ belongs to $\mathcal C$, scaling it by the reciprocal of the lower coefficient gives $w=\rho_K^k\le\widetilde h\le d^k w$ with
\[
 d\le 4\left(e^{1/2}/c\right)^{n/k}\sqrt m.
\]
When $k\ge n/2$, this is bounded by $C\sqrt m$. When $k<n/2$, John's ellipsoid theorem provides an enclosing ellipsoid within dilation $\sqrt n$ of $K$; every ellipsoid belongs to $BP_k^n$, by linear invariance and the fact that the ball has constant radial function in the cone. Hence $d_k(K)\le\sqrt n\le\sqrt{2m}$. The remaining case $m=1$ has $R$ acting as evaluation of an even function on each unoriented line, so all positive continuous even radial powers lie in the cone, giving $d_k(K)=1$. Combined with the lower bounds of Section~\ref{sec:lower} and Theorem~\ref{fixed}, this completes the proof of Theorem~\ref{order}.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}